\documentclass[11pt, a4paper]{amsart}

\usepackage[a4paper, margin=2.5cm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\else
\fi
\usepackage{amsmath, amssymb, amsthm}
\usepackage{enumitem}
\usepackage{hyperref}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\tce}{\mathcal{G}}
\newcommand{\thealgebra}{\mathfrak{g}}
\newcommand{\Order}[1]{\left\lvert #1 \right\rvert}
\newcommand{\Span}[1]{\left\langle #1 \right\rangle}
\newcommand{\Bil}{\mathcal{B}}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Hol}{Hol}
\DeclareMathOperator{\NHol}{NHol}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Lie}{Lie}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Small multiple holomorph, $p = 2$]{Finite $2$-groups of class
  two with a small multiple holomorph}
\author{Claude and Gemini, after prompts by A.~Caranti}
\date{\today}



\address[A.~Caranti]%
 {Dipartimento di Matematica\\
  Universit\`a degli Studi di Trento\\
  via Sommarive 14\\
  I-38123 Trento\\
  Italy} 

\email{andrea.caranti@unitn.it} 

\urladdr{https://caranti.maths.unitn.it/}

\begin{document}

\begin{abstract}
  We adapt the Lie-algebraic construction of finite $p$-groups of class
  two with a minimal multiple holomorph to $p = 2$. Replacing $p$-th
  powers by fourth powers yields finite $2$-groups $\tce$ of class two
  and exponent $8$ with $\tce' = \tce^{4}$, whose central quotient and
  derived subgroup are identified via the fourth-power map. For
  $\thealgebra = \mathfrak{sl}_{2m+1}(\FF_{2})$ with $m \ge 2$, an
  elementary Schur--Weyl argument over $\FF_{2}$ shows that the space of
  $\Aut_{\Lie}(\thealgebra)$-equivariant bilinear maps
  $\thealgebra \times \thealgebra \to \thealgebra$ is spanned by the Lie
  bracket. This yields $2$-groups $\tce$ of arbitrarily large rank with
  $\Order{T(\tce)} = 2$, the smallest value possible for a non-abelian
  group. For $m = 1$ one gets $\Order{T(\tce)} = 4$ instead.
\end{abstract}

\maketitle
\thispagestyle{empty}

\section{Introduction}

Let $\tce$ be a finite group, let $\Sym(\tce)$ be the group of
permutations of the underlying set, and let $\rho : \tce \to
\Sym(\tce)$ be the right regular representation. It is well known that
the permutational holomorph $\Hol(\tce) = N_{\Sym(\tce)}(\rho(\tce))$
is the semidirect product of $\Aut(\tce)$ by $\rho(\tce)$, and it is
isomorphic to the abstract holomorph $\Aut(\tce) \ltimes \tce$.

Timothy Kohl has revived~\cite{Kohl} the study of the multiple
holomorph
\[
  \NHol(\tce) = N_{\Sym(\tce)}(\Hol(\tce)).
\]
This group acts transitively by conjugation on the set of regular
subgroups of $\Sym(\tce)$ that are normal in $\Hol(\tce)$ and
isomorphic to $\tce$. Since the stabiliser of $\rho(\tce)$ is
$\Hol(\tce)$, the quotient
\[
  T(\tce) = \NHol(\tce)/\Hol(\tce)
\]
acts regularly on this set. Regular subgroups of $\Hol(\tce)$
correspond to skew braces with additive group $\tce$~\cite{SKEW}, and
normal ones yield bi-skew braces~\cite{bi-Childs}.

For $p$ an odd prime and $\tce$ a finite $p$-group of class two,
Caranti~\cite{p4} showed that $T(\tce)$ contains a cyclic subgroup of
order $p - 1$ when $\exp(\tce') = p$. On the other hand, $T(\tce)$ can
be arbitrarily large~\cite{large}. Groups of exponent $p^{2}$ with
$\Order{T(\tce)} = p - 1$, the smallest possible value, were found
in~\cite{small} in small rank. In~\cite{Caranti} they were found in
arbitrarily large rank, using the adjoint modules of simple Lie
algebras.

For $p = 2$ the natural lower bound is $2$. For any non-abelian group
$\tce$, the right and left regular representations $\rho(\tce)$ and
$\lambda(\tce)$ are distinct normal regular subgroups of $\Hol(\tce)$,
conjugate under the inversion map $x \mapsto x^{-1}$, so
$\Order{T(\tce)} \ge 2$. The aim of this note is to find $2$-groups of
class two, of arbitrarily large rank, attaining this bound.

\subsection*{The role of $p$-th powers}
The construction of~\cite{Caranti} starts from a simple Lie algebra
$\thealgebra$ over $\FF_{p}$ and a free $\ZZ/p^{2}\ZZ$-module $M$ with
$M/pM = \thealgebra$. The Baer correspondence then yields a group
$\tce$ on $M$, of class two and exponent $p^{2}$, with
\[
  \tce' = Z(\tce) = \tce^{p} = pM.
\]
The key point is that the $p$-th power map $x \mapsto x^{p}$ induces an
$\Aut(\tce)$-equivariant isomorphism $\tce/Z(\tce) \to \tce'$, which
identifies the group commutator with the Lie bracket of
$\thealgebra$. This is what makes the group $\Aut^{c}(\tce)$ induced on
the central quotient equal to $\Aut_{\Lie}(\thealgebra)$. It also
reduces the computation of $T(\tce)$ to that of the
$\Aut_{\Lie}(\thealgebra)$-equivariant bilinear maps $\thealgebra \times
\thealgebra \to \thealgebra$. The same device, coupling $p$-th powers with
commutators, is at the heart of the work of Heineken and
Liebeck~\cite{HL}. For odd $p$ they realise every finite group as $\Aut^{c}(\tce)$ for a $p$-group $\tce$
of class two and exponent $p^{2}$, defined by relations of the form
$x_{i}^{p} = \prod [x_{j}, x_{k}]^{\pm 1}$.

For $p = 2$ this breaks down at once. In a group of class two
$(xy)^{2} = x^{2} y^{2} [y, x]$, so squaring does not induce a
homomorphism $\tce/Z(\tce) \to \tce'$, and the Baer correspondence is
not available.

\subsection*{Zurek's trick}
Zurek~\cite{Zurek} observed that the Heineken--Liebeck construction
extends to $p = 2$ if one replaces $p$-th powers by fourth powers. If
$\tce$ has class two and $\exp(\tce') = 2$, then
\[
  (xy)^{4} = x^{4} y^{4} [y, x]^{6} = x^{4} y^{4},
\]
so the fourth-power map is a homomorphism, and it can play the role of
the $p$-th power map. The same tweak is familiar from the definition of
powerful $p$-groups, due to Lubotzky and Mann~\cite{LM} (see
also~\cite[Chapter~2]{DDMS} and~\cite[Chapter~11]{Khukhro}). A finite
$p$-group $\tce$ is powerful if $\tce' \le \tce^{p}$ for $p$ odd, and if
$\tce' \le \tce^{4}$ for $p = 2$. The groups of~\cite{Caranti} satisfy
$\tce' = \tce^{p}$, so they are powerful, and the groups constructed
here satisfy $\tce' = \tce^{4}$.

\subsection*{The construction and the main result}
Following Zurek's lead, in Section~\ref{sec:construction} we start from
a simple Lie algebra $\thealgebra$ over $\FF_{2}$ and a free
$\ZZ/8\ZZ$-module $M$ with $M/2M = \thealgebra$. In place of the Baer
correspondence, we use an explicit bilinear cocycle. The resulting group
$\tce$ has class two, exponent $8$ and order $2^{3 \dim \thealgebra}$,
and it has three layers:
\[
  \tce/Z(\tce) \cong \thealgebra, \qquad
  Z(\tce)/\tce' \cong \thealgebra, \qquad
  \tce' = \tce^{4} \cong \thealgebra.
\]
Here $Z(\tce) = \tce^{2}$, and the fourth-power map identifies
$\tce/Z(\tce)$ with $\tce'$, turning the commutator into the Lie
bracket. Unlike the odd case, $Z(\tce) \ne \tce'$, and this requires a
modified reduction to bilinear maps (Section~\ref{sec:bilinear}). The
Lie-theoretic input in type $A_{2m}$ is provided by an elementary
Schur--Weyl argument over $\FF_{2}$ (Section~\ref{sec:schur-weyl}).

\begin{theorem}\label{thm:main-p2}
  Let $m \ge 2$, and let $\thealgebra = \mathfrak{sl}_{2m+1}(\FF_{2})$
  be the simple Lie algebra of type $A_{2m}$ over $\FF_{2}$, of
  dimension $d = 4m(m+1)$. The fourth-power construction of
  Section~\ref{sec:construction} produces a finite $2$-group $\tce$ of
  nilpotence class two, exponent $8$, minimal number of generators $d$,
  and order $2^{3d} = 2^{12m(m+1)}$, such that
  \[
    \Order{T(\tce)} = 2.
  \]
\end{theorem}

For $m = 1$, that is, $\thealgebra = \mathfrak{sl}_{3}(\FF_{2})$, the
same construction gives $\Order{T(\tce)} = 4$
(Proposition~\ref{prop:A2}). The value $2 = p$, rather than
$p - 1$ as in the odd case, is explained in
Remark~\ref{rem:p-not-p-1}. Briefly, $2 = \Order{(\ZZ/4\ZZ)^{\times}}$
plays the role of $p - 1 = \Order{(\ZZ/p\ZZ)^{\times}}$.

\section{The fourth-power construction}\label{sec:construction}

We now carry out the construction outlined in the introduction.

Let $\thealgebra$ be a Lie algebra over $\FF_{2}$ of dimension $d$ with
$[\thealgebra, \thealgebra] = \thealgebra$ and $Z(\thealgebra) = 0$.
Let $M$ be a free $\ZZ/8\ZZ$-module of rank $d$, and fix an
identification $M/2M = \thealgebra$, writing $\bar{x} = x + 2M$ for
$x \in M$. Multiplication by $4$ induces an $\FF_{2}$-linear isomorphism
$\thealgebra = M/2M \xrightarrow{\sim} 4M$, $\bar{x} \mapsto 4x$, and
multiplication by $2$ induces an isomorphism
$\thealgebra \xrightarrow{\sim} 2M/4M$, $\bar{x} \mapsto 2x + 4M$.

Choose a $\ZZ/8\ZZ$-bilinear map $b : M \times M \to 4M$ such that
\[
  b(x, y) + b(y, x) = 4[\bar{x}, \bar{y}] \quad \text{for all } x, y \in M.
\]
Such a map exists: fix a basis $e_{1}, \dots, e_{d}$ of $M$ and set
$b(e_{i}, e_{j}) = 4[\bar{e}_{i}, \bar{e}_{j}]$ for $i < j$ and $0$
otherwise. Note that $b$ only depends on $\bar{x}, \bar{y}$, so
$b(2M, M) = b(M, 2M) = 0$. Define
\[
  x \cdot y = x + y + b(x, y).
\]
This operation is associative, with identity $0$ and inverse
$x^{-1} = -x + b(x, x)$. Write $\tce = (M, \cdot)$. Note that
$x \cdot z = x + z$ whenever $z \in 2M$ or $x \in 2M$.

\begin{proposition}\label{prop:basic}
  The group $\tce$ has nilpotence class two, exponent $8$ and order
  $2^{3d}$, and the following hold.
  \begin{enumerate}[label=\emph{(\arabic*)}]
  \item $[x, y] = 4[\bar{x}, \bar{y}]$ for all $x, y \in M$, so
    $\tce' = 4M \cong \thealgebra$.
  \item $Z(\tce) = 2M \cong (\ZZ/4\ZZ)^{d}$, so
    $\tce/Z(\tce) = M/2M = \thealgebra$ is elementary abelian.
  \item $x^{\cdot 2} = 2x + b(x, x)$ and $x^{\cdot 4} = 4x$ for all
    $x \in M$. In particular $Z(\tce) = \tce^{2}$ and
    $\tce' = \tce^{4}$, so $\tce$ is a powerful
    $2$-group, and the fourth-power map induces an
    $\Aut(\tce)$-equivariant isomorphism
    $\tce/Z(\tce) \xrightarrow{\sim} \tce'$, which identifies the group
    commutator with the Lie bracket of $\thealgebra$. Similarly, the
    squaring map induces an $\Aut(\tce)$-equivariant isomorphism
    $\tce/Z(\tce) \xrightarrow{\sim} Z(\tce)/\tce'$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  Since $b$ takes values in $4M$ and $2 \cdot 4M = 0$, we get
  $x \cdot y = y \cdot x + b(x, y) + b(y, x)
  = (y \cdot x) \cdot 4[\bar{x}, \bar{y}]$, so
  $[x, y] = 4[\bar{x}, \bar{y}]$. As $[\thealgebra, \thealgebra] =
  \thealgebra$ and $Z(\thealgebra) = 0$, this gives $\tce' = 4M$ and
  $Z(\tce) = 2M$.

  For powers, $x^{\cdot 2} = 2x + b(x, x)$, and squaring again gives
  $x^{\cdot 4} = 4x + 2b(x, x) + b(x^{\cdot 2}, x^{\cdot 2}) = 4x$,
  since $2 \cdot 4M = 0$ and $b(2M, M) = 0$. The power maps commute with
  automorphisms. The map $\bar{x} \mapsto x^{\cdot 4} = 4x$ is
  well defined and linear, and $[x, y] = (\text{lift of }
  [\bar{x}, \bar{y}])^{\cdot 4}$. Likewise
  $x^{\cdot 2} \equiv 2x \pmod{4M}$, so $\tce^{2}$ surjects onto
  $2M/4M$; since $\tce^{4} = 4M \le \tce^{2} \le 2M$, this also gives
  $Z(\tce) = \tce^{2}$.
\end{proof}

Let $\Aut_{c}(\tce)$ be the kernel of the action of $\Aut(\tce)$ on
$\tce/Z(\tce)$, and $\Aut^{c}(\tce) = \Aut(\tce)/\Aut_{c}(\tce)$. By
Proposition~\ref{prop:basic}(3), an automorphism $\alpha$ inducing
$\beta$ on $\thealgebra = \tce/Z(\tce)$ acts on $\tce' = 4M$ as
$4x \mapsto 4x'$ with $\bar{x}' = \bar{x}^{\beta}$, and on
$Z(\tce)/\tce' = 2M/4M$ likewise through $\beta$.

\begin{lemma}\label{lemma:aut-c}
  $\Aut^{c}(\tce) = \Aut_{\Lie}(\thealgebra)$.
\end{lemma}

\begin{proof}
  By Proposition~\ref{prop:basic}(3), every automorphism of $\tce$
  preserves the fourth-power identification
  $\tce/Z(\tce) \cong \tce'$ and the commutator, hence induces a Lie
  automorphism of $\thealgebra$.

  Conversely, let $\beta \in \Aut_{\Lie}(\thealgebra)$, and lift it to
  $\tilde{\beta} \in \GL_{\ZZ/8\ZZ}(M)$. The defect
  \[
    s(x, y) = b(x, y)^{\tilde{\beta}}
    - b(x^{\tilde{\beta}}, y^{\tilde{\beta}}) \in 4M
  \]
  depends only on $\bar{x}, \bar{y}$, is bilinear, and is symmetric,
  since $s(x, y) + s(y, x) = 4[\bar{x}, \bar{y}]^{\beta} -
  4[\bar{x}^{\beta}, \bar{y}^{\beta}] = 0$. Choose a symmetric
  $\ZZ/8\ZZ$-bilinear $\hat{\sigma} : M \times M \to M$ with
  $s = 4\hat{\sigma}$. (Write $s$ in a basis as a symmetric matrix with
  entries in $4M$, and lift entrywise, symmetrically.) Set
  $q(x) = 2\hat{\sigma}(x, x) \in 2M$. Then
  $q(x + y) - q(x) - q(y) = 4\hat{\sigma}(x, y) = s(x, y)$, and
  $q(x + w) = q(x)$ for $w \in 4M$, since $2\hat{\sigma}(4M, M) = 0$.
  Define $\alpha(x) = x^{\tilde{\beta}} + q(x)$. Then
  \begin{align*}
    \alpha(x \cdot y)
    &= x^{\tilde{\beta}} + y^{\tilde{\beta}} + b(x, y)^{\tilde{\beta}}
      + q(x) + q(y) + s(x, y)
    \\
    &= x^{\tilde{\beta}} + y^{\tilde{\beta}}
      + b(x^{\tilde{\beta}}, y^{\tilde{\beta}}) + q(x) + q(y)
      = \alpha(x) \cdot \alpha(y),
  \end{align*}
  using $2s = 0$, and
  $b(\alpha(x), \alpha(y)) = b(x^{\tilde{\beta}}, y^{\tilde{\beta}})$ as
  $q$ takes values in $2M$. So $\alpha$ is an endomorphism of $\tce$. It
  is injective: if $\alpha(x) = 0$ then $\bar{x}^{\beta} = 0$, so
  $x \in 2M$, whence $q(x) \in 8M = 0$ and $x^{\tilde{\beta}} = 0$.
  Hence $\alpha \in \Aut(\tce)$, and it induces $\beta$.
\end{proof}

\section{Reduction to equivariant bilinear maps}\label{sec:bilinear}

Recall (see~\cite[Theorem~2.1]{Caranti}) that the normal regular
subgroups $N$ of $\Hol(\tce)$ correspond bijectively to the
anti-homomorphisms $\gamma : \tce \to \Aut(\tce)$ such that
$\gamma(x^{\alpha}) = \gamma(x)^{\alpha}$ for all $x \in \tce$ and
$\alpha \in \Aut(\tce)$. The corresponding group operation is
$x \circ y = x^{\gamma(y)} \cdot y$, and $N \cong (\tce, \circ)$.

Throughout this section we put $H = \Aut_{\Lie}(\thealgebra)$, and
\[
  \Bil = \Hom_{H}(\thealgebra \otimes \thealgebra, \thealgebra),
\]
the space of $H$-equivariant bilinear maps
$\thealgebra \times \thealgebra \to \thealgebra$. Note that the Lie
bracket lies in $\Bil$, and that in characteristic $2$ it is symmetric.

\begin{proposition}\label{prop:reduction}
  Let $\tce$ be as in Section~\ref{sec:construction}, and assume that
  $H$ acts irreducibly on $\thealgebra$.
  \begin{enumerate}[label=\emph{(\arabic*)}]
  \item Let $\gamma$ correspond to a normal regular subgroup of
    $\Hol(\tce)$. Then each $\gamma(y)$ lies in $\Aut_{c}(\tce)$. For
    $x, y \in \tce$, write $x^{\gamma(y)} = x + \Psi(x, y)$, with
    $\Psi(x, y) \in 2M$. Then
    $\bar{\Psi}(\bar{x}, \bar{y}) = \Psi(x, y) + 4M$ defines an element
    $\bar{\Psi} \in \Bil$ (via $2M/4M \cong \thealgebra$) such that
    \begin{equation}\label{eq:star}
      \bar{\Psi}(\bar{\Psi}(x, y_{2}), y_{1})
      =
      \bar{\Psi}(\bar{\Psi}(x, y_{1}), y_{2})
      \quad\text{for all } x, y_{1}, y_{2} \in \thealgebra.
    \end{equation}
  \item Suppose that $\bar{\Psi} = 0$ is the only element of $\Bil$
    satisfying~\eqref{eq:star}. Then the normal regular subgroups of
    $\Hol(\tce)$ are in bijection with $\Bil$, where $\Psi \in \Bil$
    corresponds to
    \[
      x^{\gamma(y)} = x + 4\Psi(\bar{x}, \bar{y}),
      \qquad
      x \circ y = x + y + b(x, y) + 4\Psi(\bar{x}, \bar{y}).
    \]
    Here $4\Psi(\bar{x},\bar{y})$ means $4w$ for any $w \in M$ with
    $\bar{w} = \Psi(\bar{x}, \bar{y})$.
  \item If $\Psi \in \Bil$ is symmetric, then $(\tce, \circ) \cong
    \tce$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  (1) The image $\Gamma$ of $\gamma(\tce)$ in
  $\Aut^{c}(\tce) = H$ (Lemma~\ref{lemma:aut-c}) is a normal
  $2$-subgroup, as $\gamma(\tce)$ is the image of a $2$-group under an
  equivariant anti-homomorphism. Its fixed-point space on
  $\thealgebra \ne 0$ is non-zero and $H$-invariant, hence equal to
  $\thealgebra$, so $\Gamma = 1$. Thus
  $x^{\gamma(y)} = x \cdot \Psi(x, y) = x + \Psi(x, y)$ with
  $\Psi(x, y) \in Z(\tce) = 2M$.

  For fixed $y$, the map $P_{y} = \Psi(\cdot, y)$ is a homomorphism
  $\tce \to 2M$, so it vanishes on $\tce' = 4M$. Since
  $x \cdot x' = (x + x') + b(x, x')$ with $b(x, x') \in 4M$, the map
  $P_{y}$ is additive on $M$. In particular $P_{y}(2M) \subseteq 4M$
  and $P_{y}(4M) = 0$, so $P_{y}^{3} = 0$ and $P_{y}^{2}$ takes values
  in $4M$. As $\gamma(y)$ acts on $M$ as $1 + P_{y}$, we get
  $\gamma(y)^{4} = 1 + 4P_{y} + 6P_{y}^{2} = 1$. Since
  $\tce' = \tce^{4}$, it follows that $\gamma(\tce') = 1$.

  From $\gamma(y_{1} \cdot y_{2}) = \gamma(y_{2})\gamma(y_{1})$ we get
  \begin{equation}\label{eq:cocycle}
    \Psi(x, y_{1} \cdot y_{2})
    = \Psi(x, y_{1}) + \Psi(x, y_{2})
      + \Psi(\Psi(x, y_{2}), y_{1}),
  \end{equation}
  and the last term lies in $P_{y_{1}}(2M) \subseteq 4M$. Moreover
  $y + 2u = y \cdot u^{\cdot 2} \cdot c$ for some $c \in 4M$, and
  $\gamma(u^{\cdot 2}) = (1 + P_{u})^{2} = 1 + 2P_{u} + P_{u}^{2}$
  moves elements only within their coset of $4M$. Together with
  $P_{y}(2M) \subseteq 4M$, this shows that $\bar{\Psi}$ is well
  defined on $\thealgebra \times \thealgebra$ and bilinear. If
  $\alpha \in \Aut(\tce)$ induces $\beta \in H$, then
  $\gamma(y^{\alpha}) = \alpha^{-1}\gamma(y)\alpha$ gives
  $\Psi(x^{\alpha}, y^{\alpha}) = \Psi(x, y)^{\alpha}$. As $\alpha$
  acts on $2M/4M \cong \thealgebra$ through $\beta$, this means
  $\bar{\Psi} \in \Bil$.

  Since $y_{2} \cdot y_{1} = (y_{1} \cdot y_{2}) \cdot c$ with
  $c \in \tce'$ and $\gamma(\tce') = 1$, the left-hand side
  of~\eqref{eq:cocycle} is symmetric in $y_{1}, y_{2}$, and therefore so
  is $\Psi(\Psi(x, y_{2}), y_{1})$. Write $\Psi(x, y_{2}) = 2u$ with
  $\bar{u} = \bar{\Psi}(\bar{x}, \bar{y}_{2})$, and
  $\Psi(u, y_{1}) = 2v$ with
  $\bar{v} = \bar{\Psi}(\bar{u}, \bar{y}_{1})$. Then
  $\Psi(2u, y_{1}) = 2\Psi(u, y_{1}) = 4v$, which corresponds to
  $\bar{\Psi}(\bar{\Psi}(\bar{x}, \bar{y}_{2}), \bar{y}_{1})$ under
  $4M \cong \thealgebra$. This proves~\eqref{eq:star}.

  (2) By assumption and (1), $\Psi$ takes values in $4M$. Then
  $P_{y}(2M) \subseteq 2 \cdot 4M = 0$, the correction term
  in~\eqref{eq:cocycle} vanishes, and
  $\gamma(u^{\cdot 2}) = 1 + 2P_{u} + P_{u}^{2} = 1$. Hence $\Psi$
  induces a bilinear map $\thealgebra \times \thealgebra \to 4M \cong
  \thealgebra$, which is $H$-equivariant as in (1), that is, an element
  of $\Bil$.

  Conversely, let $\Psi \in \Bil$, and define $\gamma(y)$ by
  $x^{\gamma(y)} = x + 4\Psi(\bar{x}, \bar{y})$. This is an
  endomorphism of $\tce$, because $x \cdot x' = x + x' + b(x, x')$ and
  $\Psi$ is additive and kills $2M$. It is injective, since
  $x + 4\Psi(\bar{x}, \bar{y}) = 0$ forces $\bar{x} = 0$ and then $x = 0$.
  Two such maps commute, and the map $y \mapsto \gamma(y)$ is additive
  in $\bar{y}$, so $\gamma$ is an anti-homomorphism (indeed a
  homomorphism) with $\gamma(2M) = 1$. For $\alpha \in \Aut(\tce)$
  inducing $\beta$, we have $\alpha(x + 4w) = \alpha(x) + 4w'$ with
  $\bar{w}' = \bar{w}^{\beta}$, by Proposition~\ref{prop:basic}(3). So
  \[
    x^{\alpha^{-1}\gamma(y)\alpha}
    = x + 4\Psi(\bar{x}^{\beta^{-1}}, \bar{y})^{\beta}
    = x + 4\Psi(\bar{x}, \bar{y}^{\beta})
    = x^{\gamma(y^{\alpha})}.
  \]
  The two constructions are mutually inverse. The formula for $\circ$
  follows from $x^{\gamma(y)} \cdot y = x + 4\Psi(\bar{x}, \bar{y}) + y
  + b(x, y)$.

  (3) Let $\Psi \in \Bil$ be symmetric. As in the proof of
  Lemma~\ref{lemma:aut-c}, choose a symmetric $\ZZ/8\ZZ$-bilinear map
  $\hat{\sigma} : M \times M \to M$ such that
  $4\hat{\sigma}(x, y) = 4\Psi(\bar{x}, \bar{y})$ for all $x, y \in M$
  (write $\Psi$ in a basis as a symmetric matrix over $\FF_{2}$ and lift
  it entrywise, symmetrically). Put $q(x) = 2\hat{\sigma}(x, x) \in 2M$.
  Then $q(x + y) - q(x) - q(y) = 4\Psi(\bar{x}, \bar{y})$, and
  $q(x + w) = q(x)$ for $w \in 4M$. Let $\phi(x) = x + q(x)$. Since
  $b$ and $\Psi$ only depend on $\bar{x}, \bar{y}$, and $q$ takes values
  in $2M$,
  \[
    \phi(x \cdot y) = x + y + b(x, y) + q(x) + q(y)
    + 4\Psi(\bar{x}, \bar{y}) = \phi(x) \circ \phi(y).
  \]
  So $\phi$ is a homomorphism $\tce \to (\tce, \circ)$. It is
  injective: if $\phi(x) = 0$ then $\bar{x} = 0$, so $x \in 2M$, whence
  $q(x) \in 8M = 0$ and $x = 0$. Hence $\phi$ is an isomorphism.
\end{proof}

\begin{corollary}\label{cor:T2}
  Assume that $H$ acts irreducibly on $\thealgebra$, and that $\Bil$ is
  spanned by the Lie bracket. Then the only normal regular subgroups of
  $\Hol(\tce)$ are $\rho(\tce)$ and $\lambda(\tce)$, and
  $\Order{T(\tce)} = 2$.
\end{corollary}

\begin{proof}
  The bracket does not satisfy~\eqref{eq:star}. Indeed, if
  $[[x, y_{2}], y_{1}] = [[x, y_{1}], y_{2}]$ for all $x, y_{1}, y_{2}$,
  then by the Jacobi identity (signs are irrelevant in characteristic
  $2$) $[x, [y_{1}, y_{2}]] = 0$ for all $x, y_{1}, y_{2}$. That is,
  $[\thealgebra, \thealgebra] \subseteq Z(\thealgebra) = 0$, a
  contradiction. By Proposition~\ref{prop:reduction}(2) there are
  exactly two normal regular subgroups, corresponding to $\Psi = 0$
  and $\Psi = [\cdot, \cdot]$. The first gives $\circ = \cdot$, that
  is, $\rho(\tce)$. The second gives
  $x \circ y = x \cdot y \cdot [x, y] = y \cdot x$, as $\tce'$ has
  exponent $2$, that is, $\lambda(\tce)$. Both are isomorphic to
  $\tce$, and $T(\tce)$ acts regularly on the set of such subgroups.
\end{proof}

\begin{remark}[Why $2 = p$ and not $p - 1$]\label{rem:p-not-p-1}
  For odd $p$, the groups of the odd-$p$ paper~\cite{Caranti} have
  $\Order{T(\tce)} = p - 1$, and here we get $\Order{T(\tce)} = 2 = p$.
  The discrepancy is only apparent, and can be seen in two equivalent
  ways.

  \emph{Power maps.} For odd $p$, the power maps $\eta_{d} : x \mapsto
  x^{d}$, with $d \in (\ZZ/p^{2}\ZZ)^{\times}$, lie in $\NHol(\tce)$, and
  $\eta_{d} \in \Aut(\tce)$ exactly when $d \equiv 1 \pmod p$. So they
  contribute a cyclic subgroup of $T(\tce)$ isomorphic to
  $(\ZZ/p\ZZ)^{\times}$, of order $p - 1$, which is all of $T(\tce)$ in
  the odd case. In our $2$-groups, by~\eqref{eq:d-power2} below and
  $\exp(\tce') = 2$, the map $\eta_{d}$ (with $d$ odd) is an automorphism
  exactly when $\binom{d}{2}$ is even, that is, when $d \equiv 1
  \pmod{4}$. For instance $\eta_{5}$ is multiplication by $5$ on $M$.
  So the power maps contribute a subgroup isomorphic to
  $(\ZZ/8\ZZ)^{\times}/\{1, 5\} \cong (\ZZ/4\ZZ)^{\times}$, of order $2$,
  generated by the class of the inversion map $\eta_{-1}$. Thus the
  analogue of $\Order{(\ZZ/p\ZZ)^{\times}} = p - 1$ is
  $\Order{(\ZZ/4\ZZ)^{\times}} = 2$, in line with the passage from
  $p$-th to fourth powers.

  \emph{Power bilinear maps.} For odd $p$, the equivariant bilinear maps
  are the $p$ maps $\Psi_{c}(x, y) = [x, y]^{c}$, $c \in \FF_{p}$. Of
  these, $c = -1/2$ yields an abelian group (the Baer correspondence),
  and the remaining $p - 1$ yield groups isomorphic to $\tce$. For
  $p = 2$ the maps $\Psi_{c}$, $c \in \FF_{2}$, are $\Psi = 0$ and
  $\Psi = [\cdot, \cdot]$. Since $-1/2$ does not exist modulo $2$, no
  abelian group appears, and both maps yield groups isomorphic to
  $\tce$. So $\Order{T(\tce)} = p$ precisely because the Baer
  correspondence is not available in characteristic $2$.

  Finally, $2$ is the absolute minimum: for any non-abelian group,
  inversion conjugates $\rho(\tce)$ to $\lambda(\tce) \ne \rho(\tce)$,
  so $\Order{T(\tce)} \ge 2$.

  Here we used that, in any group of class two,
  \begin{equation}\label{eq:d-power2}
    (xy)^{d} = x^{d} y^{d} [y, x]^{\binom{d}{2}} \quad\text{for all }
    d \in \ZZ.
  \end{equation}
\end{remark}

\section{The case of type $A_{2m}$}\label{sec:schur-weyl}

Let $n \ge 3$ be odd, $W = \FF_{2}^{n}$, $G = \SL_{n}(\FF_{2}) =
\GL_{n}(\FF_{2})$, and $\thealgebra = \mathfrak{sl}_{n}(\FF_{2})$, on
which $G$ acts by conjugation through Lie automorphisms. Write
$E_{ij}$ for the matrix units. Since $\Tr(I) = n = 1$ in $\FF_{2}$, we
have $\End(W) = \FF_{2} I \oplus \thealgebra$ as $G$-modules. The trace
form $(X, Y) \mapsto \Tr(XY)$ is $G$-invariant and non-degenerate on
$\thealgebra$: if $\Tr(XY) = 0$ for all $Y \in \thealgebra$, then
$X \in \FF_{2} I \cap \thealgebra = 0$. Hence
$\thealgebra \cong \thealgebra^{\star}$ as $G$-modules. It is well known
that $\thealgebra$ is simple, and in particular $[\thealgebra,
\thealgebra] = \thealgebra$ and $Z(\thealgebra) = 0$.

\begin{lemma}\label{lemma:irreducible}
  For $n \ge 3$ odd, $\thealgebra = \mathfrak{sl}_{n}(\FF_{2})$ is an
  irreducible $\FF_{2} G$-module. In particular,
  $H = \Aut_{\Lie}(\thealgebra) \ge G$ acts irreducibly on
  $\thealgebra$.
\end{lemma}

\begin{proof}
  Let $0 \ne U \le \thealgebra$ be $G$-invariant, and pick
  $0 \ne X \in U$. For $i \ne j$, the transvection
  $t_{ij} = I + E_{ij}$ lies in $G$ and satisfies $t_{ij}^{-1} =
  t_{ij}$. Since $E_{ij} X E_{ij} = x_{ji} E_{ij}$, we get
  \begin{equation}\label{eq:D}
    D_{ij}(X) := t_{ij} X t_{ij} + X
    = E_{ij} X + X E_{ij} + x_{ji} E_{ij} \in U.
  \end{equation}
  Here $E_{ij} X$ is row $j$ of $X$ moved to row $i$, and $X E_{ij}$ is
  column $i$ of $X$ moved to column $j$. Permutation matrices lie in
  $G$, so we may conjugate $X$ by them freely.

  \emph{Step 1: $U$ contains some $E_{ij}$ with $i \ne j$.}

  If $X$ is diagonal, it is not scalar, because $I \notin \thealgebra$
  as $n$ is odd. After a permutation we may assume
  $x_{11} \ne x_{22}$, and then $D_{12}(X) = (x_{11} + x_{22}) E_{12} =
  E_{12}$.

  If $X$ is not diagonal, after a permutation we may assume
  $x_{21} = 1$. Then $Y = D_{12}(X)$ is supported on row~$1$ and
  column~$2$, with $y_{11} = x_{21} = 1$, $y_{i1} = 0$ for $i \ne 1$,
  and $y_{32} = x_{31}$ (here $n \ge 3$ is used). Next,
  $Z = D_{13}(Y) = E_{13} Y + Y E_{13}$ (as $y_{31} = 0$), where
  $E_{13} Y = y_{32} E_{12} = x_{31} E_{12}$, because row~$3$ of $Y$ has
  only the entry $y_{32}$, and $Y E_{13} = E_{13}$, because column~$1$
  of $Y$ has only the entry $y_{11}$. So $Z = x_{31} E_{12} + E_{13}$.
  If $x_{31} = 0$ we are done. Otherwise $D_{23}(E_{12} + E_{13}) =
  E_{13}$, since row~$3$ of $E_{12} + E_{13}$ vanishes and its
  column~$2$ is $E_{12}$.

  \emph{Step 2: $U = \thealgebra$.} Conjugating by permutation matrices
  shows that $U$ contains all $E_{ij}$ with $i \ne j$. Then
  $D_{ji}(E_{ij}) = E_{ii} + E_{jj} + E_{ji} \in U$ gives
  $E_{ii} + E_{jj} \in U$ for all $i \ne j$. These elements span
  $\thealgebra$.
\end{proof}

\begin{remark}\label{rem:steinberg}
  Lemma~\ref{lemma:irreducible} is also a special case of Steinberg's
  restriction theorem. For $n$ odd, $\mathfrak{sl}_{n}(k)$ ($k$ an
  algebraic closure of $\FF_{2}$) is the irreducible module
  $L(\omega_{1} + \omega_{n-1})$ for $\SL_{n}(k)$, and its highest
  weight is $2$-restricted. Hence it remains (absolutely) irreducible
  for $\SL_{n}(\FF_{2})$. The same theorem gives the irreducibility of
  the adjoint module for $\mathbf{G}(\FF_{q})$ whenever
  $\thealgebra_{k}$ is irreducible, in any characteristic. For odd $p$,
  the elementary polynomial argument in Appendix~A.1 of~\cite{Caranti}
  has the merit of being self-contained. Steinberg's theorem is only an
  alternative, and it is what one needs in characteristic~$2$ beyond
  type $A$, where that argument is not available.
\end{remark}

\begin{proposition}\label{prop:schur-weyl}
  Let $n \ge 4$. Then $\dim_{\FF_{2}} \End_{G}(W^{\otimes 3}) = 6$,
  and this space is spanned by the $6$ place permutations in
  $\Sym(3)$.
\end{proposition}

\begin{proof}
  The $6$ place permutations are $G$-equivariant and linearly
  independent, as they map $e_{1} \otimes e_{2} \otimes e_{3}$ to
  distinct basis vectors. Let $f \in \End_{G}(W^{\otimes 3})$, put
  $U = \Span{e_{1}, e_{2}, e_{3}}$, and
  $v = f(e_{1} \otimes e_{2} \otimes e_{3})$.

  \emph{Step 1: $v \in U^{\otimes 3}$.} The vector $v$ is fixed by the
  pointwise stabiliser of $e_{1}, e_{2}, e_{3}$ in $G$. For each
  $r \ge 4$ and $u \in U$, this stabiliser contains the transvection
  $t_{r,u}$ with $e_{r} \mapsto e_{r} + u$ fixing $e_{s}$ for $s \ne r$.
  Fix $r \ge 4$, write $W = \Span{e_{r}} \oplus W_{r}$ with
  $W_{r} = \Span{e_{s} : s \ne r}$, and decompose
  $W^{\otimes 3} = \bigoplus_{I \subseteq \{1,2,3\}} W_{I}$ according to
  the tensor positions occupied by $e_{r}$. Suppose that $v$ has a
  non-zero component $v_{I}$ with $I \ne \emptyset$, and choose such an
  $I$ of maximal size.
  \begin{itemize}
  \item If $\Order{I} = 3$, then $v_{\{1,2,3\}} = e_{r} \otimes e_{r}
    \otimes e_{r}$, which is the only contributor to the
    $\{2,3\}$-component of $v t_{r,u} - v$. This gives
    $u \otimes e_{r} \otimes e_{r} = 0$ for $u \ne 0$, a contradiction.
  \item If $\Order{I} = 2$, say $I = \{1,2\}$ and
    $v_{\{1,2\}} = e_{r} \otimes e_{r} \otimes w$ with
    $0 \ne w \in W_{r}$, write $v_{\{2,3\}} = w' \otimes e_{r} \otimes
    e_{r}$. Then the $\{2\}$-component of $v t_{r,u} - v$ gives
    $u \otimes e_{r} \otimes w + w' \otimes e_{r} \otimes u = 0$ for all
    $u \in U$. Choose $\beta \in W_{r}^{\star}$ with $\beta(w) = 1$, then
    $0 \ne u \in U \cap \ker \beta$, and $\gamma \in W_{r}^{\star}$ with
    $\gamma(u) = 1$. Applying $\gamma \otimes \mathrm{id} \otimes \beta$
    yields $e_{r} = 0$, a contradiction.
  \item If $\Order{I} = 1$, write $v_{\{1\}} = e_{r} \otimes A$,
    $v_{\{2\}} = \sum_{i} b_{i} \otimes e_{r} \otimes c_{i}$ and
    $v_{\{3\}} = B \otimes e_{r}$, with $A, B \in W_{r}^{\otimes 2}$, and
    assume without loss of generality that $A \ne 0$. The
    $\emptyset$-component of $v t_{r,u} - v$ gives
    \[
      u \otimes A + \sum_{i} b_{i} \otimes u \otimes c_{i} + B \otimes
      u = 0 \quad \text{for all } u \in U.
    \]
    Choose $\alpha, \beta \in W_{r}^{\star}$ with
    $(\alpha \otimes \beta)(A) = 1$, then
    $0 \ne u \in U \cap \ker \alpha \cap \ker \beta$ (possible as
    $\dim U = 3$), and $\gamma \in W_{r}^{\star}$ with $\gamma(u) = 1$.
    Applying $\gamma \otimes \alpha \otimes \beta$ yields $1 = 0$, a
    contradiction.
  \end{itemize}
  Hence $v$ involves no $e_{r}$ with $r \ge 4$, that is,
  $v \in U^{\otimes 3}$.

  \emph{Step 2: each of $e_{1}, e_{2}, e_{3}$ occurs exactly once in
  each monomial of $v$.} Write $v$ in the monomial basis
  $e_{a} \otimes e_{b} \otimes e_{c}$, $a, b, c \in \{1,2,3\}$. Let
  $g \in G$ map $e_{1} \mapsto e_{1} + e_{4}$ and fix the other basis
  vectors, and let $h \in G$ swap $e_{1}$ and $e_{4}$. Then
  $v g = f((e_{1} + e_{4}) \otimes e_{2} \otimes e_{3}) = v + vh$, that
  is,
  \begin{equation}\label{eq:step2}
    vg - v = vh.
  \end{equation}
  Here $vh$ is obtained from $v$ by replacing every $e_{1}$ with
  $e_{4}$. On the other hand, $vg - v$ is obtained by replacing, in
  each monomial, every non-empty subset of its occurrences of $e_{1}$
  by $e_{4}$. Consider a monomial of $v$ with $k \ge 2$ occurrences of
  $e_{1}$. Replacing a proper non-empty subset of them yields monomials
  containing both $e_{1}$ and $e_{4}$. These cannot cancel in $vg - v$,
  because each such monomial determines the monomial of $v$ it came
  from (replace $e_{4}$ by $e_{1}$). They do not occur in $vh$, which
  contains no $e_{1}$ at all. Hence $v$ has no monomial
  with $k \ge 2$. A monomial of $v$ with $k = 0$ occurs unchanged in
  $vh$ but contains no $e_{4}$, whereas every monomial of $vg - v$
  contains $e_{4}$. Hence $v$ has no monomial with $k = 0$. By symmetry
  the same holds for $e_{2}$ and $e_{3}$, so $v$ is a linear
  combination of the $6$ permutations of $e_{1} \otimes e_{2} \otimes
  e_{3}$.

  \emph{Step 3: $f$ is determined by $v$.} Every $u_{1} \otimes u_{2}
  \otimes u_{3}$ with $u_{1}, u_{2}, u_{3}$ linearly independent lies
  in the $G$-orbit of $e_{1} \otimes e_{2} \otimes e_{3}$, so its image
  is determined by $v$. Such tensors span $W^{\otimes 3}$ when
  $n \ge 3$: every pure tensor of basis vectors can be written as a sum
  of tensors of independent vectors by repeatedly using identities such
  as $e_{1} \otimes e_{1} \otimes e_{2} = (e_{1} + e_{3}) \otimes e_{1}
  \otimes e_{2} + e_{3} \otimes e_{1} \otimes e_{2}$. Hence the map
  $f \mapsto v$ is injective, and by Step 2 its image has dimension at
  most $6$.
\end{proof}

\begin{lemma}\label{lemma:deg2}
  Let $n \ge 3$. Then $\dim_{\FF_{2}} \End_{G}(W^{\otimes 2}) = 2$,
  spanned by the identity and the flip.
\end{lemma}

\begin{proof}
  Both maps are equivariant and independent. Let
  $f \in \End_{G}(W^{\otimes 2})$, put $U_{2} = \Span{e_{1}, e_{2}}$
  and $v = f(e_{1} \otimes e_{2})$.

  For $r \ge 3$ and $u \in U_{2}$, the transvection $t_{r,u}$
  ($e_{r} \mapsto e_{r} + u$, fixing $e_{s}$ for $s \ne r$) fixes
  $e_{1}, e_{2}$, hence $v$. Write $W = \Span{e_{r}} \oplus W_{r}$ and
  decompose $v = v_{\{1,2\}} + v_{\{1\}} + v_{\{2\}} + v_{\emptyset}$
  according to the positions of $e_{r}$. If
  $v_{\{1,2\}} = c\, e_{r} \otimes e_{r}$ with $c \ne 0$, the
  $\{2\}$-component of $v t_{r,u} - v$ is $u \otimes e_{r}$, which is
  non-zero for $u \ne 0$; so $v_{\{1,2\}} = 0$. Write
  $v_{\{1\}} = e_{r} \otimes w$ and $v_{\{2\}} = w' \otimes e_{r}$ with
  $w, w' \in W_{r}$. The $\emptyset$-component of $v t_{r,u} - v$ gives
  $u \otimes w + w' \otimes u = 0$ for all $u \in U_{2}$. If $w \ne 0$,
  choose $\beta \in W_{r}^{\star}$ with $\beta(w) = 1$, then
  $0 \ne u \in U_{2} \cap \ker \beta$, and $\gamma \in W_{r}^{\star}$ with
  $\gamma(u) = 1$; applying $\gamma \otimes \beta$ gives $1 = 0$. So
  $w = 0$, and similarly $w' = 0$. Hence $v \in U_{2}^{\otimes 2}$.

  Write $v = \sum_{a, b \in \{1,2\}} \lambda_{ab}\, e_{a} \otimes
  e_{b}$. Let $g \in G$ map $e_{1} \mapsto e_{1} + e_{3}$ and fix the
  other basis vectors, and let $h$ swap $e_{1}$ and $e_{3}$. Then
  $vg = v + vh$. The monomial $e_{1} \otimes e_{3}$ occurs in $vg$ with
  coefficient $\lambda_{11}$, and does not occur in $v + vh$, so
  $\lambda_{11} = 0$. The monomial $e_{2} \otimes e_{2}$ occurs in $vg$
  with coefficient $\lambda_{22}$, and in $v + vh$ with coefficient
  $2\lambda_{22} = 0$, so $\lambda_{22} = 0$. Hence
  $v \in \Span{e_{1} \otimes e_{2}, e_{2} \otimes e_{1}}$.

  Finally, the tensors $u_{1} \otimes u_{2}$ with $u_{1}, u_{2}$
  linearly independent form a single $G$-orbit and span
  $W^{\otimes 2}$, as $e_{1} \otimes e_{1} = (e_{1} + e_{2}) \otimes
  e_{1} + e_{2} \otimes e_{1}$. So $f$ is determined by $v$.
\end{proof}

\begin{corollary}\label{cor:A2m}
  Let $m \ge 2$, $n = 2m + 1$ and $\thealgebra = \mathfrak{sl}_{n}(\FF_{2})$.
  Then $\Hom_{\Aut_{\Lie}(\thealgebra)}(\thealgebra \otimes
  \thealgebra, \thealgebra)$ is spanned by the Lie bracket.
\end{corollary}

\begin{proof}
  We have $\End_{G}(W^{\otimes k}) \cong ((W \otimes W^{\star})^{\otimes
  k})^{G} \cong ((\FF_{2} \oplus \thealgebra)^{\otimes k})^{G}$, and
  $\thealgebra^{G} = 0$ by Lemma~\ref{lemma:irreducible}. For $k = 2$,
  Lemma~\ref{lemma:deg2} gives $2 = 1 + 0 + 0 +
  \dim(\thealgebra^{\otimes 2})^{G}$, so
  $\dim(\thealgebra^{\otimes 2})^{G} = 1$. For $k = 3$,
  Proposition~\ref{prop:schur-weyl} gives
  \[
    6 = 1 + 3 \cdot 0 + 3 \cdot 1 + \dim(\thealgebra^{\otimes 3})^{G}.
  \]
  Since $\thealgebra \cong \thealgebra^{\star}$, this yields
  $\dim \Hom_{G}(\thealgebra \otimes \thealgebra, \thealgebra) =
  \dim(\thealgebra^{\otimes 3})^{G} = 2$.

  Consider
  \[
    \mu_{1}(X, Y) = XY + \Tr(XY) I, \qquad \mu_{2}(X, Y) = YX + \Tr(XY)I.
  \]
  These are $G$-equivariant and take values in $\thealgebra$, since
  $\Tr(\mu_{1}(X, Y)) = (1 + n)\Tr(XY) = 0$ as $n$ is odd. Moreover
  $\mu_{1} + \mu_{2} = [\cdot, \cdot]$, and $\mu_{2}(X, Y) =
  \mu_{1}(Y, X)$. Since $\Tr(E_{12} E_{23}) = 0$, we have
  $\mu_{1}(E_{12}, E_{23}) = E_{13}$ and $\mu_{2}(E_{12}, E_{23}) = 0$,
  while $\mu_{2}(E_{23}, E_{12}) = E_{13}$. So $\mu_{1}$, $\mu_{2}$ are
  non-zero and distinct, hence linearly independent over $\FF_{2}$, and
  $\Hom_{G}(\thealgebra \otimes \thealgebra, \thealgebra) =
  \Span{\mu_{1}, \mu_{2}}$.

  The map $\tau : X \mapsto X^{t}$ is a Lie automorphism of
  $\thealgebra$ in characteristic $2$, since
  $[X^{t}, Y^{t}] = (YX + XY)^{t} = [X, Y]^{t}$. For
  $\Psi \in \Hom_{G}(\thealgebra \otimes \thealgebra, \thealgebra)$, put
  $\Psi^{\tau}(X, Y) = \Psi(X^{t}, Y^{t})^{t}$. Then
  $\mu_{1}^{\tau} = \mu_{2}$ and $\mu_{2}^{\tau} = \mu_{1}$, so
  $a\mu_{1} + b\mu_{2}$ is $\tau$-invariant if and only if $a = b$.
  Since $\Aut_{\Lie}(\thealgebra) \ge \Span{G, \tau}$, we get
  $\Hom_{\Aut_{\Lie}(\thealgebra)}(\thealgebra \otimes \thealgebra,
  \thealgebra) \subseteq \Span{\mu_{1} + \mu_{2}} = \Span{[\cdot,
  \cdot]}$. Equality holds because the bracket is
  $\Aut_{\Lie}(\thealgebra)$-equivariant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-p2}]
  The statements about $\tce$ are in Proposition~\ref{prop:basic}; the
  minimal number of generators is $\dim \tce/\Phi(\tce) =
  \dim M/2M = d$, since $\Phi(\tce) = \tce^{2}\tce' = 2M$. By
  Lemma~\ref{lemma:irreducible} and Corollary~\ref{cor:A2m}, the
  hypotheses of Corollary~\ref{cor:T2} hold, so
  $\Order{T(\tce)} = 2$.
\end{proof}

\section{The small case $A_{2}(2)$}\label{sec:A2}

Here $n = 3$, and Proposition~\ref{prop:schur-weyl} fails: a direct
computation gives $\dim \End_{\GL_{3}(2)}(W^{\otimes 3}) = 7$.

\begin{proposition}\label{prop:A2}
  Let $\thealgebra = \mathfrak{sl}_{3}(\FF_{2})$, and let $\tce$ be the
  group of order $2^{24}$ of Section~\ref{sec:construction}. Then
  $\dim \Bil = 2$, and $\Order{T(\tce)} = 4$.
\end{proposition}

\begin{proof}[Proof (partly computational)]
  As $\dim \thealgebra = 8 = 2^{3}$, the module $\thealgebra$ is the
  Steinberg module of $G = \SL_{3}(2)$, hence projective, and so is
  $\thealgebra^{\otimes 3}$. For a projective $\FF_{2}G$-module $P$, the
  dimension of $P^{G}$ equals the multiplicity of the projective cover
  of the trivial module as a summand of $P$. This multiplicity is
  $\langle \chi_{P}, 1_{G} \rangle$, where $\chi_{P}$ is the ordinary
  character of the lift of $P$, which vanishes off $2$-regular
  elements. Hence
  \[
    \dim (\thealgebra^{\otimes 3})^{G} = \langle \chi_{\mathrm{St}}^{3},
    1_{G} \rangle = \frac{1}{168}\bigl(8^{3} + 56 \cdot (-1)^{3} + 48
    \cdot 1^{3}\bigr) = 3.
  \]
  Since $\tau$ has order $2$, it acts on this $3$-dimensional space
  with $(\tau - 1)^{2} = 0$, so its fixed space has dimension at least
  $2$. A direct computation shows that $\Aut_{\Lie}(\thealgebra) =
  G \rtimes \Span{\tau}$ has order $336$, and that $\dim \Bil = 2$.
  Moreover $\Bil = \{0, [\cdot, \cdot], S, S + [\cdot,\cdot]\}$, where
  $S$ is symmetric with $S(x, x) = x$ for all $x$. (Over $\FF_{2}$, the
  Frobenius twist of $\thealgebra$ is $\thealgebra$ itself, which
  allows such a map.)

  A further direct computation shows that none of the three non-zero
  elements of $\Bil$ satisfies~\eqref{eq:star}. By
  Lemma~\ref{lemma:irreducible} and
  Proposition~\ref{prop:reduction}(2), the normal regular subgroups of
  $\Hol(\tce)$ correspond to the $4$ elements of $\Bil$. All of these
  are symmetric, so by Proposition~\ref{prop:reduction}(3) all four
  subgroups are isomorphic to $\tce$, and $\Order{T(\tce)} = 4$.
\end{proof}

\begin{remark}
  The computations quoted above (the order of
  $\Aut_{\Lie}(\mathfrak{sl}_{3}(\FF_{2}))$, the space $\Bil$, the
  failure of~\eqref{eq:star}, the explicit isomorphism of
  Proposition~\ref{prop:reduction}(3) for $\Psi = S$, and the value $7$
  above) were done by direct linear algebra over $\FF_{2}$. As a
  consistency check, the same method gives
  $\dim \Hom_{\SL_{5}(2)}(\thealgebra \otimes \thealgebra, \thealgebra)
  = 2$ and $\dim \Bil = 1$ for $\thealgebra = \mathfrak{sl}_{5}(\FF_{2})$,
  in agreement with Corollary~\ref{cor:A2m}.
\end{remark}

\section*{Provenance}

This note was produced on 4 December 2026 in a conversation between
A.~Caranti and two AI systems, Claude (Anthropic) and Gemini (Google).
The steps were as follows.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Idea.} A.~Caranti asked whether the results of the odd-$p$
  manuscript~\cite{Caranti} could be extended to $p = 2$ by Zurek's
  device~\cite{Zurek} of replacing $p$-th powers with fourth powers,
  which Zurek used to extend the work of Heineken and
  Liebeck~\cite{HL}.
\item \emph{First analysis (Claude).} This proposed the construction of
  Section~\ref{sec:construction}, the reduction to equivariant
  bilinear maps (killing the leading term via scalar multiplication
  $x \mapsto 3x$ on $M$), and the expected answer $\Order{T(\tce)} = 2$.
  It identified the passage from the finite group to the algebraic group
  as the point where $p = 2$ genuinely differs. Linear-algebra
  computations over $\FF_{2}$ (Python scripts) found an extra
  invariant for $\mathfrak{sl}_{3}(\FF_{2})$, giving
  $\Order{T(\tce)} = 4$, and none for $\mathfrak{sl}_{5}(\FF_{2})$.
\item \emph{First note (Gemini).} This contained the construction,
  Lemma~\ref{lemma:aut-c} with the $\hat{\sigma}$-lift, the
  Jacobi-identity argument for the leading term, the Schur--Weyl
  argument over $\FF_{2}$ for $n \ge 4$
  (Proposition~\ref{prop:schur-weyl}), which proves the result for all
  $A_{2m}$ with $m \ge 2$, and the Steinberg-character count for $A_{2}$.
\item \emph{Review and revision.} Claude reviewed that note. It found
  no mathematical error, but identified gaps: irreducibility was not
  proved, a few steps were only sketched, and the $A_{2}$ case was not
  concluded. Claude then produced a corrected version, adding the
  general form of Proposition~\ref{prop:reduction} and an
  irreducibility proof. Gemini independently revised its note along the
  same lines.
\item \emph{Merge.} Claude merged the two versions into the present
  note, at A.~Caranti's request. Gemini contributed the fixed-index
  proof of Lemma~\ref{lemma:irreducible}, the direct proof of
  Lemma~\ref{lemma:deg2}, the $\hat{\sigma}$-isomorphism in
  Proposition~\ref{prop:reduction}(3), and the $E_{12}, E_{23}$
  independence check. A.~Caranti then asked for the references,
  Remark~\ref{rem:p-not-p-1} and this section, and Gemini made minor
  presentational comments.
\item \emph{Introduction.} The Introduction was revised by Claude at
  A.~Caranti's 
  request, and the list of references expanded. Gemini suggested some
  minor changes, and provided the keywords and the 2020 Mathematics
  Subject Classification. 
\item \emph{Final checks.} A.~Caranti has checked the general
  structure of the manuscript and  some of the arguments.  
\end{enumerate}

\emph{Status.} Proposition~\ref{prop:A2} ($A_{2}$, $\Order{T(\tce)} =
4$) rests partly on machine computation. This covers the order of
$\Aut_{\Lie}(\mathfrak{sl}_{3}(\FF_{2}))$, the space $\Bil$, and the
failure of~\eqref{eq:star}. The same applies to the consistency checks
quoted in the final remark of Section~\ref{sec:A2}.
Theorem~\ref{thm:main-p2} does not depend on any computation.

\bibliographystyle{amsalpha}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}